\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm]{geometry}
\usepackage{amssymb,microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={The optimal constant 4 in Newman's inequality: near extremizers and a spectral gap criterion for real exponential determinants},
  pdfauthor={Shiwei Chen},
  pdfsubject={Approximation theory and exponential sums},
  pdfkeywords={Newman inequality, Muntz polynomials, differentiation, spectral gaps, generalized Vandermonde determinants}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\Vd}{\mathcal V}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\diag}{diag}

\begin{document}
\title[Newman's inequality and spectral gaps]
 {The optimal constant 4 in Newman's inequality:\\
 near extremizers and a spectral gap criterion\\
 for real exponential determinants}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID: \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 22, 2026}

\begin{abstract}
For a finite set of nonnegative real exponents with at least one
positive exponent, let \(\sigma\) be their sum. On the span of the
corresponding powers the uniform norm of \(r\,\dd/\dd r\) on \([0,1]\)
is strictly less than \(4\sigma\), proving a conjecture of Borwein
and Erd\'elyi. The ratio to \(\sigma\) tends to four precisely when
the largest exponent is \(o(\sigma)\). After rescaling and a change of phase,
every near extremizer then converges to \(\cos\sqrt{8v}\). We classify
the lower endpoints with and without constants, prove sharp bounds
in terms of the least spectral gap, and characterize the sign of the
mixed logarithmic derivatives of generalized Vandermonde quotients.
\end{abstract}
\maketitle

\section{Introduction}

Let \(P(r)=\sum_{\lambda\in\Lambda}c_\lambda r^\lambda\) be a
M\"untz polynomial \cite{Muntz}, with \(\Lambda\subset[0,\infty)\)
finite. Newman \cite{Newman} showed that the norm of the weighted derivative
\(P\mapsto rP'\) is comparable to \(\sigma=\sum_{\lambda\in\Lambda}\lambda\),
with upper bound \(11\sigma\). Borwein and Erd\'elyi obtained \(9\sigma\)
by a modification of Newman's argument and recorded Frappier's bound
\(8.29\sigma\) \cite{BEp,BEpos,Frappier}. In the conjectures following
\cite[Theorem~2.1]{BEp} and \cite[Theorem~1.2]{BEpos}, they proposed
the sharp inequality
\[
  \norm{rP'}_{[0,1]}\le 4\sigma\norm{P}_{[0,1]}.
\]
The norms are uniform, and \(rP'\) takes its continuous value zero
at the origin.

With \(r=e^{-x}\) the operator becomes \(-\dd/\dd x\) on the
half-line. Order the exponents, adjoining zero if needed, and write
\[
 \lambda_0=0<\lambda_1<\cdots<\lambda_n,\qquad
 \delta=\min_{1\le j\le n}(\lambda_j-\lambda_{j-1}),\qquad
 \Delta=\lambda_n/\sigma .
\]
Adjoining zero leaves \(\sigma\) unchanged. Let \(M,M_0\) be the
differentiation norms on
\[
 V=\spn\{e^{-\lambda_j x}:1\le j\le n\},\qquad V_0=\C+V,
 \qquad \norm{h}=\sup_{x\ge0}|h(x)|.
\]
All statements about these norms hold over both \(\R\) and \(\C\).

\begin{theorem}[Borwein--Erd\'elyi conjecture and sharp gap bounds]\label{thm:sharp}
Suppose that \(\Lambda\) contains at least one positive exponent,
so \(n\ge1\) and \(\sigma>0\). Then
\begin{equation}\label{eq:gap}
  4(\sigma-\lambda_n)+2n\delta\ \le\ M_0\ \le\ 4\sigma-2n\delta .
\end{equation}
Equality on either side holds exactly when \(\lambda_j=j\delta\)
for \(0\le j\le n\). In particular \(M<M_0<4\sigma\), and the
constant \(4\) is best possible in both spaces.
\end{theorem}

Constants give \(0=0\); a single positive rate gives \(M=\sigma\)
and \(M_0=2\sigma\).

\newpage
\begin{theorem}[Extremal spectra]\label{thm:spectra}
Under the hypotheses of Theorem~\ref{thm:sharp},
\(M\ge\sigma\) and \(M_0\ge2\sigma\), both strictly if \(n>1\).
For any sequence of such spectra, with \(n\) allowed to vary,
\begin{equation}\label{eq:iff}
 \frac{M}{\sigma}\longrightarrow4
 \quad\Longleftrightarrow\quad
 \frac{M_0}{\sigma}\longrightarrow4
 \quad\Longleftrightarrow\quad \Delta\longrightarrow0 .
\end{equation}
At the lower endpoints,
\[
 \frac{M_0}{\sigma}\longrightarrow2\quad\Longleftrightarrow\quad
 \Delta\longrightarrow1,\qquad
 \frac{M}{\sigma}\longrightarrow1\quad\Longleftrightarrow\quad
 n=1\ \text{eventually}.
\]
\end{theorem}

The spectral criteria have counterparts for the functions themselves.
The natural variable near \(r=1\) is \(v=-\sigma\log r\).
We use the entire function
\(\cos\sqrt{8v}=\sum_{k\ge0}(-8v)^k/(2k)!\).

\begin{theorem}[Rigidity of near extremizers]\label{thm:vectors}
Let \(p_N\) have norm one in \(V_N\) or \(V_{0,N}\), put
\(h_N(v)=p_N(v/\sigma_N)\), and let \(t_N\ge0\). Then
\[
 |h_N'(t_N)|\longrightarrow4
 \quad\Longleftrightarrow\quad
 \begin{cases}
  t_N\longrightarrow0,\\
  \omega_N h_N(v)\longrightarrow\cos\sqrt{8v}
    \ \text{locally uniformly on \(\C\)}
 \end{cases}
\]
where the right side requires the existence of phases \(|\omega_N|=1\).
There are two corresponding equivalences at the lower endpoints:
\begin{itemize}
\item In \(V_{0,N}\), if \(M_{0,N}/\sigma_N\to2\), replace \(4\)
and the cosine by \(2\) and \(2e^{-v}-1\).
\item In \(V_N\), if \(M_N/\sigma_N\to1\), replace them by
\(1\) and \(e^{-v}\).
\end{itemize}
\end{theorem}

One may take \(t_N\) to be any point at which the derivative attains
its maximum modulus. In particular, all such points approach the left
endpoint in the rescaled variable whenever the derivatives approach the
indicated norm.

The proof of Theorem~\ref{thm:sharp} in Section~\ref{sec:trace} is
elementary. For each intermediate level of an alternating function,
we add the \emph{signed} slopes over its inverse images. The derivative
of this sum splits into a trace and one correction at each root.
An extra order of contact at a single root would force too many
sign changes. This gives the gap in \eqref{eq:gap}.

For rigidity we need to follow each correction away from its root.
An integral over interlacing arrays supplies the comparison in
Section~\ref{sec:comparison}. As the upper bound is approached,
the spaces must approximate a whole family of divided differences
of the limiting function. Each such approximation imposes a residue
condition on its Laplace transform. Together the conditions remove
all possible poles away from zero, even when exponents coalesce.
Sections~\ref{sec:upper} and~\ref{sec:lower} use this observation
and a separation of the fastest term to prove
Theorems~\ref{thm:spectra} and~\ref{thm:vectors}.

The same contact argument has a two-point form. For an increasing real
list \(\alpha=(\alpha_0,\ldots,\alpha_n)\) write
\[
 \Vd_\alpha(X)=\det[e^{-\alpha_j x_i}]_{1\le i\le n+1,\,0\le j\le n},
 \qquad
 P_d(X)=\frac{\Vd_\alpha(X)}{\Vd_{(0,d,\ldots,nd)}(X)} .
\]

\begin{theorem}[Real spectral gap criterion]\label{thm:criterion}
Let \(n\ge1\), \(\alpha_0<\cdots<\alpha_n\) be real, and \(d>0\).
The quotient \(P_d\) extends to a positive real analytic function on
\(\R^{n+1}\). For any fixed pair of different coordinates \(s,t\),
\[
 \partial_s\partial_t\log P_d(X)\le0\quad\text{for all }X
 \quad\Longleftrightarrow\quad
 \alpha_j-\alpha_{j-1}\ge d\quad(1\le j\le n).
\]
Under this gap condition, equality at one configuration for one pair
forces \(\alpha_j=\alpha_0+jd\) for every \(j\). In that case
\(P_d(X)=\exp(-\alpha_0\sum_i x_i)\).
\end{theorem}

Section~\ref{sec:curvature} computes the supremum of this mixed
derivative with \(s,t\) held fixed. The result applies also when the
two coordinates have the same value. Throughout, a partial derivative
acts on just one coordinate, including at a coincidence.

\section{The sign-change and trace proof}\label{sec:trace}

\subsection{A quotient at common zeros}
We start with the zero count that will be used in both contact
arguments. A nonzero real exponential sum with distinct real rates has
at most as many real zeros, counted with multiplicity, as there are
sign changes in its nonzero coefficients ordered by increasing rate.
Indeed, put \(r=e^{-x}\), divide out the smallest power, and
differentiate in \(r\). This deletes the first sign. If the first two
signs agree, the derivative initially has the sign of the function,
so there is an extra derivative zero before the first positive root,
if one exists. In the other case Rolle's theorem suffices. Induction
proves the assertion. Combining terms of equal rate cannot increase
the variation: the sign of a nonzero sum occurs in the block being
combined.

Let \(E_\alpha\) denote the real span of the \(n+1\) exponentials
with rates \(\alpha_0<\cdots<\alpha_n\), and \(E_\alpha^+\) the span
after deleting \(\alpha_0\). Write \(\gamma=\min_j(\alpha_j-\alpha_{j-1})\),
where \(1\le j\le n\).

\begin{lemma}\label{lem:contact}
Suppose \(g\in E_\alpha\), \(h\in E_\alpha^+\) are independent and
vanish on a multiset \(Y\) of \(n-1\) real points, with the prescribed
multiplicities. After cancellation of the common zeros the quotient
\(R=g/h\) is real analytic on \(\R\), and
\[
 R'\ne0,\qquad R''/R'\ge\gamma .
\]
Equality at one point occurs exactly for an arithmetic progression
of rates.
\end{lemma}

\begin{proof}
The zero count accounts for every zero of \(h\) and forces its \(n\)
coefficients to be nonzero and alternating. It also shows that the
coefficient of the slowest rate in \(g\) is nonzero: otherwise some
nontrivial combination of \(g,h\) would have at most \(n-1\) terms
and at least \(n-1\) zeros. A stationary point \(w\) of \(R\) would
give \(g-R(w)h\) at least \(n-1+2\) zeros, since the multiplicities
add even at a point of \(Y\). Thus we can choose signs so that
\(R'>0\). At \(+\infty\),
\(R(x)\sim c e^{(\alpha_1-\alpha_0)x}\) with \(c>0\), also with
the corresponding differentiated asymptotics.

If \(R''(w)=aR'(w)\) for \(0<a\le\gamma\), choose \(A,B\) so that
\(A+B e^{ax}\) matches \(R\) and \(R'\) at \(w\). It then matches
\(R''\) as well. Thus \(g-(A+B e^{ax})h\) has at least \(n+2\)
zeros. In order of increasing rate its terms occur at
\[
 \alpha_0,\ \alpha_1-a,\ \alpha_1,\ \alpha_2-a,\ \ldots,\
 \alpha_n-a,\ \alpha_n .
\]
The \(n\) shifted coefficients alternate. Between each two consecutive
ones the single intervening coefficient allows only one change of
sign. The two ends give at most two more. Hence at most \(n+1\)
changes are possible, even after merging tied rates. The sum must
vanish identically. Since \(B\ne0\), each \(\alpha_j-a\) must
coincide with \(\alpha_{j-1}\).

For \(a<\gamma\) equality is therefore impossible, and \(R''/R'>a\)
near \(+\infty\), hence everywhere. Let \(a\uparrow\gamma\).
For equally spaced rates, \(e^{\gamma x}h\) and \(h\) form a basis
of the two-dimensional space vanishing on \(Y\), so \(R\) is affine
in \(e^{\gamma x}\).
\end{proof}

\subsection{The trace at the roots}
For \(0\ne g\in E_\alpha\) with \(n\) distinct real roots
\(Z=(z_1,\ldots,z_n)\), put \(A_\alpha=\sum_{j=0}^n\alpha_j\) and
\[
 S(g)=-\sum_{i=1}^n\frac{g''(z_i)}{2g'(z_i)} .
\]
All the roots are simple. We claim that
\begin{equation}\label{eq:trace}
 A_\alpha-\alpha_n+\frac{n\gamma}{2}
 \ \le\ S(g)\ \le\
 A_\alpha-\alpha_0-\frac{n\gamma}{2},
\end{equation}
with strict inequalities unless the rates are equally spaced.
Indeed, let \(L_i\in E_\alpha^+\) be the cardinal functions at \(Z\),
so \(L_i(z_j)=\mathbf 1_{i=j}\). The zero count gives invertibility.
Apply Lemma~\ref{lem:contact} to \(R_i=g/L_i\), omitting \(z_i\)
from \(Z\). As \(R_i(z_i)=0\) and \(L_i(z_i)=1\),
\[
 \frac{g''(z_i)}{2g'(z_i)}
  =L_i'(z_i)+\frac{R_i''(z_i)}{2R_i'(z_i)}
  \ \ge\ L_i'(z_i)+\frac{\gamma}{2}.
\]
The matrix of differentiation on \(E_\alpha^+\) in the cardinal
basis is \((L_j'(z_i))_{ij}\). Its trace in the exponential basis is
\(-\sum_{j=1}^n\alpha_j\). Summing proves the upper bound
in \eqref{eq:trace}; applying it to \(g(-x)\) with the reversed
negated rates proves the lower bound. For an arithmetic progression
the bounds agree.

\subsection{Alternation and the norm of differentiation}
We use \([0,\infty]\) with the limiting value at its right endpoint.
There are real functions \(T\in V_0\) and \(U\in V\) of norm one with
\[
 \begin{aligned}
 T(x_j)&=(-1)^j,& 0=x_0<x_1<\cdots<x_n&=\infty,\\
 U(u_j)&=(-1)^j,& 0=u_0<u_1<\cdots<u_{n-1}&<\infty .
 \end{aligned}
\]
For \(n=1\) take \(T=2e^{-\lambda_1 x}-1\) and
\(U=e^{-\lambda_1 x}\). In general, in either space of dimension \(k\)
approximate the fastest term uniformly by the \(k-1\) slower ones.
A best approximation exists by finite dimensionality. The nonconstant
error has finitely many contacts with its norm, since each interior
contact is a zero of its derivative. In a system containing the
constant, a zero at infinity can be counted once: the constant
coefficient then vanishes.

Suppose the contacts form \(q<k\) successive runs of like sign.
Choose a finite point in each intervening gap and a nonzero combination
of the \(q\) slowest terms vanishing at those \(q-1\) points. All the
zeros are simple and there are no others among the possible contacts.
After a choice of sign, subtracting a small positive multiple improves
the error on neighborhoods of all the contacts and preserves the
strict bound on the compact remainder. Thus there are at least \(k\)
alternating contacts. The derivative has at most \(n-1\) zeros in
either space. This forces exactly the displayed contacts after
normalization, since \(U(\infty)=0\). On each intervening arc the
function is strictly monotone; \(U\) also tends monotonically from
its last contact to zero.

For either set of contacts \(w_0,\ldots,w_{k-1}\) let \(\ell_j\)
be the cardinal functions in the corresponding space. For \(j>0\),
\(\ell_j\) vanishes simply at zero and changes sign \(j-1\) times
between zero and \(w_j\). Thus
\(\operatorname{sgn}(-\ell_j'(0))=(-1)^j\).
Also \(\ell_0'(0)<0\): between its successive zeros, including
infinity in both spaces, Rolle's theorem uses all the possible
derivative zeros. In the last interval the function has an interior
extremum since both endpoint values are zero. The case \(n=1\)
follows directly. Interpolation now gives
\[
 -h'(0)=\sum_{j=0}^{k-1}(-1)^j|\ell_j'(0)|h(w_j).
\]
All the weights are strictly positive. The alternating function attains
the norm of this functional even over the complex field, and right
translation contracts the uniform norm. Hence
\[
 M_0=-T'(0),\qquad M=-U'(0)<M_0 .
\]
For strictness, in the interpolation formula for \(V_0\) every
\(h\in V\) loses the positive weight at infinity.

\subsection{Summing the signed slopes}
For \(-1<y<1\) let \(z_i=z_i(y)\in(x_{i-1},x_i)\) be the unique
root of \(T-y\) on that arc. Define \(K(y)=\sum_i T'(z_i)\).
The roots are simple, so
\begin{equation}\label{eq:slope}
 -\tfrac12 K'(y)=S(T-y),\qquad K(-1+)=0,\qquad K(1-)=-M_0 .
\end{equation}
Indeed \(z_i'=1/T'(z_i)\), and all slopes at interior contacts
and at infinity vanish. Only the branch ending at zero contributes
to the difference of the limits.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Apply \eqref{eq:trace} to \(T-y\) with the rates
\(0,\lambda_1,\ldots,\lambda_n\). Integrating \eqref{eq:slope}
first on compact subintervals and then taking endpoint limits gives
\[
 M_0=2\int_{-1}^1 S(T-y)\,\dd y .
\]
This proves \eqref{eq:gap}. For unequal gaps both inequalities are
strict already on any interior interval of positive length. The
width of the resulting interval for \(M_0\) is
\(4(\lambda_n-n\delta)\), four times the total excess of the gaps
over their minimum.

For the consecutive exponents \(0,1,\ldots,n\) both bounds equal
\(2n^2\). The alternating function is the shifted Chebyshev
polynomial \cite{Chebyshev,Rivlin}
\[
 T(x)=\mathcal T_n(2e^{-x}-1),\qquad
 \mathcal T_n(\cos\theta)=\cos(n\theta).
\]
Thus \(M_0/\sigma=4n/(n+1)\to4\).
For fixed \(\eta>0\), \(e^{-\eta x}T(x)\) has norm one and
derivative \(-2n^2-\eta\) at zero. Its space has positive rates
\(\eta,\eta+1,\ldots,\eta+n\), with sum \(n(n+1)/2+(n+1)\eta\).
This gives the same limiting ratio without constants.
\end{proof}

\section{A determinant comparison for individual roots}\label{sec:comparison}

The trace computes a sum. To study the loss at a particular root we
compare two determinants that differ in just one node. The relevant
monotonicity comes from positive association of interlacing arrays.

\subsection{The integral and its logarithmic derivatives}
For \(a_1<\cdots<a_m\) real, fix the top row \(u^{(m)}=a\)
of a Gelfand--Tsetlin array and impose
\[
 u_j^{(r+1)}\le u_j^{(r)}\le u_{j+1}^{(r+1)}
 \qquad (1\le j\le r<m).
\]
Write \(S_r=\sum_j u_j^{(r)}\), \(S_0=0\), \(D_r=S_r-S_{r-1}\).
With Lebesgue measure on the free entries, set
\begin{equation}\label{eq:integral}
 H_a(X)=\int\exp\Big(-\sum_{r=1}^m X_rD_r\Big)\,\dd u
       =\frac{\det[e^{-X_i a_j}]_{i,j=1}^m}
                    {\prod_{i<j}(X_i-X_j)} .
\end{equation}
For distinct \(X_i\) the second equality follows by induction
starting at \(m=1\). Fix the penultimate row \(v\). After removing
\(e^{-X_m S_m}\), the factor \(e^{X_m\sum_j v_j}\) enters the
columns of the smaller determinant. Integrating each \(v_j\)
from \(a_j\) to \(a_{j+1}\) gives the entries
\[
 \frac{e^{-(X_i-X_m)a_j}-e^{-(X_i-X_m)a_{j+1}}}{X_i-X_m},
 \qquad i,j<m.
\]
Subtracting each next original column from its predecessor in
\([e^{-(X_i-X_m)a_j}]_{i,j=1}^m\) and expanding along the last row
gives precisely the numerator determinant after the row denominators
are extracted. Restoring \(e^{-X_m S_m}\) proves \eqref{eq:integral}.
The integral is symmetric, positive and real analytic at all real
nodes, including repeated ones: the domain is compact and has
nonempty interior in the free coordinates.

\begin{lemma}\label{lem:association}
Put \(d_i^a=-\partial_{X_i}\log H_a\). Then
\begin{equation}\label{eq:comparison}
 a_1\le d_i^a\le a_m,\qquad \sum_i d_i^a=\sum_j a_j,\qquad
 \partial_{X_j}d_i^a\ge0\quad(i\ne j).
\end{equation}
The first two inequalities are strict for \(m>1\).
Increasing \(a_1\) while keeping it below \(a_2\) cannot decrease
any \(d_i^a\).
\end{lemma}

\begin{proof}
For the probability density proportional to the integrand,
\(d_i^a=\E D_i\). Interlacing gives
\(u_1^{(i)}\le D_i\le u_i^{(i)}\), and strict interlacing holds
almost everywhere. The sum telescopes.

For the mixed derivative, first permute the nodes and their derivative
indices together so that the two chosen slots are \(1,m\). This is
legitimate by symmetry of \(H_a\). In this order the exponent is
\[
 -X_m S_m+\sum_{r<m}(X_{r+1}-X_r)S_r,
\]
so the density factors by position subject to the interlacing
constraints. At the two ends \(D_1=S_1\), \(D_m=S_m-S_{m-1}\);
consequently
\[
 \partial_{X_m}d_1^a=-\Cov(D_1,D_m)=\Cov(S_1,S_{m-1})\ge0.
\]
It is these two row sums, rather than arbitrary intermediate
increments, that are increasing in all free entries.

Here is the positive association argument in the form needed,
following Fortuin, Kasteleyn and Ginibre \cite{Fortuin}. On an
enclosing box replace each constraint \(u\le v+c\) by the factor
\(\exp[-L(u-v-c)_+]\). Each factor and hence the full positive
density \(p\) is log-supermodular:
\[
 p(x\wedge y)p(x\vee y)\ge p(x)p(y),
\]
where the minimum and maximum are coordinatewise. Indeed the
increment of \((u-v-c)_+\) on increasing \(u\) is nonincreasing in
\(v\). For such a density, increasing functions have nonnegative
covariance. In one dimension this follows by taking two independent
copies and multiplying the differences. Inductively, conditioning on
the last coordinate preserves log-supermodularity. Changing its value
from \(s\) to \(t>s\) tilts the conditional law by the increasing
ratio \(p(\cdot,t)/p(\cdot,s)\). The induction hypothesis makes every
increasing conditional mean nondecreasing. The conditional covariance
formula and the one-dimensional case finish the induction.
Bounded convergence as \(L\to\infty\) restores the constraints.
The proof also works for counting measure on a finite integer box.

Finally, move slot \(i\) to the first position. Raising \(a_1\)
to \(a_1'<a_2\) multiplies the density by a constant and conditions
on the increasing event \(u_1^{(m-1)}\ge a_1'\). Its covariance with
\(S_1\) is nonnegative, proving the last assertion.
\end{proof}

\subsection{A common node for different determinants}
Suppose \(F\) belongs to the span for \(a\) and has \(m-1\) distinct
real roots \(Z=(z_1<\cdots<z_{m-1})\). Then
\[
 F(u)=c\,H_a(Z,u)\prod_j(u-z_j),\qquad c\ne0.
\]
Indeed the determinant with final node \(u\) satisfies the same
\(m-1\) conditions, which leave only one dimension. At a simple
root this gives
\[
 \frac{F''(z_i)}{2F'(z_i)}
   =\sum_{j\ne i}\frac1{z_i-z_j}-\beta_i,\qquad
 \beta_i=d_m^a(Z,z_i)=d_i^a(Z,z_i).
\]
The last equality is symmetry of the two single-slot derivatives
at a repeated node. The reciprocal terms cancel in pairs. In each
term keep slot \(i\) fixed and move the last slot to the same
extreme node. With \(A=\sum a_j\), Lemma~\ref{lem:association}
gives
\begin{equation}\label{eq:repeat}
 A-\beta_1=\sum_{i<m}d_i^a(Z,z_1)
 \ \le\ S(F)=\sum_{i<m}\beta_i\ \le\
 \sum_{i<m}d_i^a(Z,z_{m-1})=A-\beta_{m-1}.
\end{equation}
In particular for \(a=(0,\lambda_1,\ldots,\lambda_n)\),
\(F=T-y\), this proves \(S(F)<\sigma\), giving the upper constant
four again by \eqref{eq:slope}.

\begin{proposition}\label{prop:lower}
The following bounds hold:
\[
 M_0\ge 2\sigma+(\sigma-\lambda_n),\qquad
 M\ge M_0/2,\qquad M\ge4(\sigma-\lambda_n)-2\lambda_1 .
\]
\end{proposition}

\begin{proof}
The one-rate case is immediate. For \(n\ge2\) write
\(B=\sum_{i=2}^n\beta_i\) for \(T-y\). Moving the last slot to
\(z_2\) in these terms gives
\[
 B\ge \sigma-d_1^a(Z,z_2)-\beta_2\ge\sigma-\lambda_n-B .
\]
Adding \(S\ge\sigma-\beta_1\) to \(S=\beta_1+B\) and integrating
proves the first assertion. Subtracting \(T(\infty)\) from \(T\)
gives the second.

For the third assertion use \(U\) in place of \(T\). Define \(K_U\)
by summing the slopes at all finite nonnegative roots of \(U-y\).
Put \(\epsilon=(-1)^{n-1}\), the sign of the last contact.
For \(\epsilon y>0\), \(0<|y|<1\), there are \(n\) roots and
\eqref{eq:repeat} gives \(-K_U'/2\ge\sigma-\lambda_n\).
For \(\epsilon y<0\), \(0<|y|<1\), there are only \(n-1\) roots \(Z\).
Use the two lists
\[
 a^0=(0,\lambda_2,\ldots,\lambda_n),\qquad
 a^1=(\lambda_1,\lambda_2,\ldots,\lambda_n).
\]
In each space let \(F_j\) vanish at \(Z\) and have slowest
coefficient one. If \(c_1\) is the coefficient of \(e^{-\lambda_1 x}\)
in \(U\), then
\[
 U-y=(-y)F_0+c_1F_1.
\]
Indeed the difference involves only the \(n-1\) common rates and
vanishes at \(n-1\) points. The coefficient \(c_1\) is nonzero by
the \(n-1\) zeros of \(U\); its sign is \(\epsilon\). Thus the two
multipliers have the same sign. Both \(F_j\) are positive beyond
the last root and change sign simply at each root. Their derivatives
therefore agree in sign at each root. It follows that
\(-U''/(2U')\) there is a convex combination of the corresponding
ratios for \(F_0,F_1\). The reciprocal terms are identical, and
raising the smallest rate increases \(\beta_i\) weakly by
Lemma~\ref{lem:association}. Consequently
\[
 -K_U'/2\ge S(F_0)\ge\sigma-\lambda_1-\lambda_n .
\]
The slope sum is continuous through \(y=0\): the extra root escapes
to infinity with vanishing slope and all remaining roots stay simple.
Its endpoint limits are \(0\) and \(-M\). Integrating over the two
half-intervals proves the result.
\end{proof}

In particular both lower bounds in Theorem~\ref{thm:spectra}
are strict for \(n>1\). The last estimate already proves that
\(\Delta\to0\) suffices in \eqref{eq:iff}.

\subsection{The interpolation identity}
Return to \(a=(0,\lambda_1,\ldots,\lambda_n)\) and \(F=T-y\).
Write \(\lambda=(\lambda_1,\ldots,\lambda_n)\) and set
\[
 b_i=d_i^\lambda(Z),\qquad
 G_i(u)=b_i-d_i^a(Z,u),\qquad C_i=G_i(z_i)=b_i-\beta_i .
\]
Expanding the determinant along its final row as \(u\to+\infty\)
leaves the nonzero positive-rate minor. Its derivatives in the
\(z_i\) have the same limiting expansion, and the extra Vandermonde
factors have logarithmic derivatives tending to zero. Hence
\(d_i^a(Z,u)\to b_i\). By \eqref{eq:comparison},
\(0\le G_i(u)\le\lambda_n\) on the real line and \(G_i(u)\le C_i\)
for \(u\ge z_i\). Since \(\sum_i b_i=\sigma\), we have
\begin{equation}\label{eq:loss}
 4\sigma-M_0=2\int_{-1}^1\sum_i C_i(y)\,\dd y .
\end{equation}

Let \(L_i\) be cardinal at \(z_i\) in \(V\). Then
\begin{equation}\label{eq:cardinal}
 T'(z_i)L_i(u)
  =\frac{T(u)-y}{u-z_i}-(T(u)-y)G_i(u),
\end{equation}
with continuous values at the roots. To see this, first regard \(Z\)
as independent interpolation data. The function
\(A_Z=1-\sum_j L_j\) vanishes on \(Z\) and equals one at infinity.
Differentiation of the constraints gives
\(\partial_{z_i}A_Z(u)=-A_Z'(z_i)L_i(u)\), since the partial
derivative lies in \(V\). By expansion in the last row,
\[
 \frac{H_a(Z,u)}{H_\lambda(Z)}
   =\frac{A_Z(u)}{\prod_j(u-z_j)} .
\]
The sign of the constant-column cofactor cancels the sign from
reversing the \(n\) differences. Logarithmic differentiation in
\(z_i\) gives
\(G_i(u)=-A_Z'(z_i)L_i(u)/A_Z(u)+1/(u-z_i)\).
Now substitute \(A_Z=(T-y)/(T(\infty)-y)\) to obtain
\eqref{eq:cardinal}. In particular, comparison of the linear terms
at \(u=z_i\) gives
\[
 C_i=\frac{F''(z_i)}{2F'(z_i)}-L_i'(z_i)
    =\frac{(F/L_i)''(z_i)}{2(F/L_i)'(z_i)} .
\]
Thus \(C_i\) is exactly the correction to the trace in
Section~\ref{sec:trace}.

\section{The upper endpoint}\label{sec:upper}

Divide each rate by \(\sigma\), equivalently replace \(p(x)\) by
\(p(v/\sigma)\). We henceforth write \(\sigma=1\) and suppress the
sequence index when possible. For \(h\) in the augmented space,
iteration of Theorem~\ref{thm:sharp} gives
\(\norm{h^{(k)}}\le4^k\norm{h}\). Taylor expansion at zero shows
that bounded vectors in the varying spaces form a normal family on
\(\C\), with \(|h(v)|\le\norm{h}e^{4|v|}\).

\subsection{The functions forced by near equality}
Suppose \(M_0\to4\). From any subsequence extract one on which
\(T\to f\) locally uniformly on \(\C\) and the positive rates,
arranged in decreasing order and padded with zeros, converge
coordinatewise to
\[
 \rho_1\ge\rho_2\ge\cdots\ge0,\qquad
 \sum_j\rho_j\le1,\qquad \tau=1-\sum_j\rho_j .
\]
Here \(f(0)=1,\ f'(0)=-4\), and \(|f|\le1\) on the positive
half-line. We will show that \(\tau=1\). Take a further subsequence
on which the losses in \eqref{eq:loss} are summable. Then
\(C_1(y)\to0\) for almost every fixed \(y\in(-1,1)\).

For \(15/16<y<1\), the first root \(z_1(y)\) lies eventually in
\((0,1/16)\): indeed \(T'(0)\le-3\) eventually and
\(\norm{T''}\le16\), so \(T'\le-2\) on this interval. The root
converges to the unique \(z\) there satisfying \(f(z)=y\).
By \eqref{eq:cardinal}, \(\norm{T'(z_1)L_1}\le4+2=6\).
At every such level for which \(C_1(y)\to0\), these vectors converge
on \(u>1/16\) to
\[
 f_z(u)=\frac{f(u)-f(z)}{u-z},
\]
since \(0\le G_1(u)\le C_1(y)\) there. Normality and the identity
theorem give locally uniform convergence on \(\C\). Thus for infinitely
many distinct \(z\), both \(f\) and \(f_z\) are limits of bounded
vectors along the \emph{same} sequence of spectra.

\subsection{Meromorphic limits and their growth}
The next lemma separates the effect of positive limiting rates from
that of the remaining sum \(\tau\).

\begin{lemma}\label{lem:transform}
Let \(h_N\in V_{0,N}\) have \(\norm{h_N}\le A\) and converge locally
uniformly to \(h\) along spectra with the above coordinatewise limits.
For \(\Re w>0\) put
\[
 R_h(w)=\frac1w\int_0^\infty e^{-t/w}h(t)\,\dd t .
\]
Then \(R_h\) extends meromorphically to \(\C\); its only possible
poles are \(-1/\rho_j\) for \(\rho_j>0\), with orders at most the
multiplicities of the corresponding rates. At zero,
\([w^k]R_h=h^{(k)}(0)\).
If all the poles are removable, \(u\mapsto h(u^2)\) is entire of
exponential type at most \(\sqrt{8\tau}\).
\end{lemma}

\begin{proof}
For one row write \(h_N(t)=c_0+\sum_j c_j e^{-\lambda_jt}\) and set
\[
 R_N(w)=c_0+\sum_j\frac{c_j}{1+\lambda_j w},\qquad
 B_N(w)=\prod_j\frac{1+\lambda_j w}{1+\lambda_j(2-w)} .
\]
The integral gives \(|R_N(w)|\le A|w|/\Re w\) in the right
half-plane. On \(\Re w=1\), \(|B_N|=1\) and \(|w|=|w-2|\).
In the closed half-plane \(\Re w\le1\), the rational function
\(J_N=B_NR_N/(w-2)\) has no pole and tends to zero at infinity.
The maximum principle gives
\begin{equation}\label{eq:reflection}
 |J_N(w)|\le A\qquad(\Re w\le1).
\end{equation}
Locally uniformly in \(\Re w<1\),
\[
 B_N(w)\longrightarrow e^{2\tau(w-1)}B_\rho(w),\qquad
 B_\rho(w)=\prod_{\rho_j>0}\frac{1+\rho_j w}{1+\rho_j(2-w)} .
\]
Indeed, after the largest \(k\) rates the remaining rates are at most
\(1/(k+1)\). On any fixed compact set, for large \(k\) each tail
logarithm is \(2\lambda_j(w-1)+O(\lambda_j^2)\), with total error
\(O(1/(k+1))\). Pass to the limit first for the finite prefix, then
let \(k\) increase.

By \eqref{eq:reflection} the \(J_N\) form a normal family, and
their limit \(J\) is uniquely determined on this half-plane:
on \(0<w<1\) dominated convergence gives
\[
 J(w)=e^{2\tau(w-1)}B_\rho(w)R_h(w)/(w-2).
\]
This identity supplies the asserted continuation. Every positive
\(\rho\) has finite multiplicity and the product has no other zeros.
Near zero \(R_N\to R_h\) locally uniformly by division, and
\([w^k]R_N=h_N^{(k)}(0)\), proving the coefficient formula.

Suppose now \(R_h\) is entire. Then \(J\) vanishes at every zero of
\(B_\rho\) to at least the same order. Each factor of \(B_\rho\)
maps \(\Re w<1\) conformally onto the unit disk. By the Schwarz
lemma, division of \(J\) by any finite prefix of the product preserves
the bound \(A\). Letting the prefix grow and filling in removable
points gives
\[
 |R_h(w)|\le
 \begin{cases}
   A|w-2|e^{2\tau(1-\Re w)},&\Re w<1,\\
   A|w|,&\Re w\ge1 .
 \end{cases}
\]
By coefficient extraction, for every \(r>0\),
\[
 h(v)=\frac1{2\pi i}\oint_{|w|=r}R_h(w)e^{v/w}\frac{\dd w}{w},
 \qquad
 |h(v)|\le A(r+2)e^{2\tau(1+r)+|v|/r}.
\]
Take \(v=u^2\) and \(r=|u|/\sqrt{2\tau+\varepsilon}\) for
\(\varepsilon>0\). Letting \(|u|\to\infty\) and then
\(\varepsilon\downarrow0\) gives the claimed type, also for \(\tau=0\).
\end{proof}

\subsection{Eliminating the poles}
Write \(F(s)\) and \(W_z(s)\) for the ordinary Laplace transforms of
\(f\) and \(f_z\). By Lemma~\ref{lem:transform}, the formula
\(R_h(1/s)/s\) continues each to \(\C\setminus\{0\}\), with possible
poles at the negative numbers \(-\rho_j\). Transforming
\((u-z)f_z(u)=f(u)-f(z)\) gives
\[
 (e^{zs}W_z(s))'=-e^{zs}\big(F(s)-f(z)/s\big).
\]
At \(-\rho<0\) the derivative on the left has zero residue.
If the principal part of \(F\) there is
\(\sum_{k=1}^p a_{-k}(s+\rho)^{-k}\), we get
\begin{equation}\label{eq:residue}
 0=e^{z\rho}\Res_{s=-\rho}\big(e^{zs}F(s)\big)
   =\sum_{k=1}^p a_{-k}\frac{z^{k-1}}{(k-1)!}.
\end{equation}
This polynomial vanishes at infinitely many \(z\), so every
coefficient vanishes. This is where a family of levels is essential:
one residue condition alone would leave higher principal parts
undetermined. Thus \(R_f\) is entire and \(g(u)=f(u^2)\) has type at
most \(\sqrt{8\tau}\).

\subsection{The equality case in Bernstein's inequality}
We give the short interpolation argument for the second derivative
form of Bernstein's inequality \cite{Bernstein}, retaining the
equality information for complex-valued functions. If \(g\) is entire
of type at most \(b_0\) and \(|g|\le1\) on \(\R\), then
\(|g(x+iy)|\le e^{b_0|y|}\). In fact, for \(b>b_0\) the function
\(e^{ibu}g(u)\) is bounded on the real and positive imaginary axes.
Phragm\'en--Lindel\"of in the two upper quadrants gives boundedness
in the upper half-plane, and the maximum principle for bounded
analytic functions there gives the bound one. Use \(e^{-ibu}\) in
the lower half-plane and let \(b\downarrow b_0\).

For \(b\ge b_0,\ b>0\), integrate \(g(u)/(u^2\sin(bu))\) around
the squares \(\max(|\Re u|,|\Im u|)=(k+1/2)\pi/b\).
On the boundary \(|\sin(bu)|\) is bounded below by a positive
constant times \(e^{b|\Im u|}\) for \(k\ge1\), so the integral
is \(O(1/k)\). Summing the residues gives
\begin{equation}\label{eq:bernstein}
 -g''(0)=\frac{b^2}{3}g(0)
  +\frac{2b^2}{\pi^2}\sum_{j\in\Z\setminus\{0\}}
             \frac{(-1)^jg(j\pi/b)}{j^2}.
\end{equation}
Taking \(g(u)=\cos(bu)\) shows that the absolute coefficients sum
to \(b^2\). Thus \(|g''(0)|\le b_0^2\) by passage to the limit.
If \(g\) is even and \(-g''(0)=b^2>0\) at \(b=b_0\), taking real
parts in \eqref{eq:bernstein} forces \(g(j\pi/b)=(-1)^j\) for every
integer \(j\). The quotient
\((g(u)-\cos(bu))/\sin(bu)\) is entire and uniformly bounded on the
same squares. It is constant by Liouville's theorem and odd by
evenness of \(g\), hence zero.

For \(g(u)=f(u^2)\) we have \(|g|\le1\) on \(\R\). Consequently
\[
 8=-g''(0)=-2f'(0)\le8\tau\le8 .
\]
Thus \(\tau=1\), every \(\rho_j=0\), and \(f(v)=\cos\sqrt{8v}\).
Since the initial subsequence was arbitrary, \(M_0\to4\) implies
\(\Delta\to0\). Together with Proposition~\ref{prop:lower} and
\(M<M_0\), this completes \eqref{eq:iff}.

\subsection{The location of a near maximum}
Suppose \(|h_N'(t_N)|\to4\) in Theorem~\ref{thm:vectors}.
By \eqref{eq:iff}, \(\Delta_N\to0\). Choose \(\omega_N\) so that
\(\omega_N h_N'(t_N)=-|h_N'(t_N)|\). The translated functions
\(\omega_N h_N(t_N+\cdot)\) remain in the unit ball. In
Lemma~\ref{lem:transform} we now have \(\tau=1\) and no possible
poles for \emph{any} subsequential limit. Applying
\eqref{eq:bernstein} to its composition with \(u^2\) shows that each
limit is \(\cos\sqrt{8v}\). Normality gives convergence of the
whole sequence. If \(t_N\ge\eta>0\) on a subsequence, evaluation
at \(v=-\eta\) gives values of modulus at most one tending to
\(\cosh\sqrt{8\eta}>1\). Thus \(t_N\to0\) and the translations
can be removed. The converse follows from local uniform convergence
of the derivatives by Cauchy's formula.

\section{The lower endpoints and coalescing exponents}\label{sec:lower}

\subsection{A single dominant rate}
Keep \(\sigma=1\). By Proposition~\ref{prop:lower}, either
\(M_0\to2\) or \(M\to1\) forces \(\Delta\to1\).
Conversely, suppose \(\Delta\to1\). Write any augmented unit vector
as \(h(v)=a e^{-\Delta v}+w(v)\), with \(w\) in the slower space,
and put \(r=1-\Delta\). Then \(\norm{w}\le1+|a|\) and
\(\norm{w'}\le4r(1+|a|)\). For \(r>0\), comparing \(h(0)\) and
\(h(r^{-1/2})\) gives
\[
 |a|\big(1-e^{-\Delta/\sqrt r}-4\sqrt r\big)\le 2+4\sqrt r .
\]
For \(r=0\), \(w\) is constant and \(|a|\le2\). Thus uniformly
\(|a|\le2+o(1)\) and \(\norm{w'}=o(1)\), proving \(M_0\to2\).

If \(n\ge2\) along a subsequence, the test function
\(2e^{-\Delta v}-e^{-\lambda_1v}\) belongs to \(V\), has norm one
and has derivative of modulus \(2\Delta-\lambda_1\to2\) at zero.
Indeed its modulus for \(v\ge0\) is at most \(e^{-\lambda_1v}\).
This precludes \(M\to1\). A single positive rate gives \(M=1\)
in this normalization. This finishes Theorem~\ref{thm:spectra}.

Now let \(|h_N'(t_N)|\to2\) with \(M_{0,N}\to2\).
The preceding estimates force \(|a|\to2\) and \(t_N\to0\).
Rotate the vector so \(a\to2\). At \(r^{-1/2}\) the fast term tends
to zero, and the variation of \(w\) back to zero is \(O(\sqrt r)\);
use infinity when \(r=0\). Hence \(|w(0)|\le1+o(1)\).
Together with \(|a+w(0)|\le1\) this implies \(w(0)\to-1\).
The bounds \(\norm{w^{(k)}}\le(4r)^k\norm{w}\) give \(w\to-1\)
locally uniformly on \(\C\). The limit after rotation is therefore
\(2e^{-v}-1\). When \(M_N\to1\) the unaugmented space eventually
consists of multiples of \(e^{-v}\); its unit vectors differ only
by phase, and derivative modulus tending to one forces \(t_N\to0\).
Both converses again follow by differentiation. This proves
Theorem~\ref{thm:vectors}.

\subsection{Confluence versus repetition}
Writing the same power several times leaves its span unchanged:
one first adds the coefficients and counts the exponent once.
A confluent rate \(\lambda>0\) of multiplicity \(k\), in contrast,
contributes the \(k\) functions \(x^j e^{-\lambda x}\), \(0\le j<k\),
and contributes \(k\lambda\) to \(\sigma\). The zero rate, if present,
is simple.

The endpoint classifications of Theorems~\ref{thm:spectra}
and~\ref{thm:vectors} extend to these confluent spaces, with \(n\)
counting positive rates with multiplicity. To see this, split each
cluster into nearby distinct positive rates and take successive
divided differences in the rate. The basis functions and their first
\(x\)-derivatives converge uniformly on the half-line to the
corresponding derivatives in the rate divided by factorials.
Indeed the required derivatives are bounded there by a fixed
polynomial in \(x\) times \(e^{-\lambda x/2}\) for rates near
\(\lambda\). Convergence also holds on complex compact sets.
The limiting functions are independent, as one sees by removing
the slowest polynomial times exponential successively. On the unit
sphere of coefficients the limiting function norm therefore has a
positive minimum, giving convergence of the operator norms.
For the \(N\)-th row, take the splitting fine enough to approximate
both norm ratios and \(\Delta\) within \(1/N\), and any prescribed
normalized vector and its derivative within \(1/N\) on the rescaled
disk of radius \(N+t_N\). This transfers the classifications.
The strict upper bound follows by applying \eqref{eq:iff} to a
constant sequence of confluent lists.

\begin{example}
For \(m\ge1\) the exponents \(0,m,m+1\) give the alternating function
\[
 1-2\frac{r^m(1-r)}{q^m(1-q)},\qquad q=\frac{m}{m+1}.
\]
The maximum of \(r^m(1-r)\) occurs at \(q\), so differentiation
at \(1\) gives
\[
 M_0=2(m+1)(1+1/m)^m,\qquad \frac{M_0}{2m+1}\longrightarrow e .
\]
After division of the rates by \(m\), the limiting space is
\(\spn\{1,e^{-x},xe^{-x}\}\), with alternating function
\(1-2e\,xe^{-x}\). Simply merging the two positive rates would
instead give ratio \(2\).
\end{example}

For real exponents the interpolation weights in
Section~\ref{sec:trace} explain why complex coefficients do not
change the norms. For nonreal exponents with positive real part
the corresponding sharp uniform estimate remains an open problem:
is \(4\sum_j|\lambda_j|\) an upper bound for the differentiation
norm on the half-line?

\section{Mixed logarithmic curvature of exponential determinants}
\label{sec:curvature}

Return to the real spectrum \(\alpha_0<\cdots<\alpha_n\) and its
minimum gap \(\gamma\). Positivity and real analyticity of \(P_d\)
follow at once by writing it as a ratio of the two functions in
\eqref{eq:integral}. For \(a>0\) define
\[
 B_a(v)=\frac1{v^2}-\frac{a^2}{4\sinh^2(av/2)},\qquad
 B_a(0)=\frac{a^2}{12}.
\]
For fixed \(v\) this is strictly increasing in \(a\): for \(v\ne0\)
use \(w\coth w>1\) at \(w=a|v|/2\).

\begin{proposition}\label{prop:envelope}
Fix the values of two different slots \(s,t\) and write \(Y\)
for the other \(n-1\) nodes. Then
\begin{equation}\label{eq:envelope}
 \sup_{Y\in\R^{n-1}}\partial_s\partial_t\log P_d(Y,s,t)
       =B_d(t-s)-B_\gamma(t-s).
\end{equation}
The supremum is attained at a finite configuration if and only if
all the gaps are \(\gamma\), in which case every configuration attains it.
\end{proposition}

\subsection{A two-point contact bound}
Use the multiset \(Y\) in Lemma~\ref{lem:contact}. The zero count
implies independence of the \(n-1\) vanishing conditions in both
spaces: append additional evaluations at distinct new points to
obtain a square invertible system. Choose \(h,g\) spanning the
vanishing subspace, with \(h\in E_\alpha^+\) and \(R=g/h\)
increasing. For \(0<a\le\gamma\), put \(q(x)=e^{ax}\).

First observe that for \(A,B\in\spn\{g,h\}\), \(B\ne0\),
\[
 A+qB\equiv0\qquad\text{or}\qquad A+qB
       \text{ has at most }n+2\text{ real zeros with multiplicity}.
\]
Before merging equal rates the coefficient order is
\(B_0,A_0,B_1,A_1,\ldots,B_n,A_n\). Fill every missing position
temporarily with an arbitrary nonzero sign. The \(B\)-subsequence
still has at least \(n-1\) variations since \(B\) vanishes on \(Y\).
Each variation forces exactly one of the two steps through the
intermediate \(A\)-position to preserve sign. These pairs of steps
are disjoint, leaving at most \(2n+1-(n-1)=n+2\) changes.
Deleting the inserted signs and combining tied rates cannot increase
the count.

For \(s\ne t\) we claim
\begin{equation}\label{eq:kernel}
 K_R(s,t):=\frac{R'(s)R'(t)}{(R(t)-R(s))^2}
  \ \le\ K_q(s,t)=\frac{a^2}{4\sinh^2(a(t-s)/2)} .
\end{equation}
Suppose equality holds. Put \(D_R=R(t)-R(s)\),
\(D_q=q(t)-q(s)\), \(b=q'(s)D_R/(D_q R'(s))\), and form
\[
 E=(q-q(s))(g-R(t)h)-b(q-q(t))(g-R(s)h).
\]
The quotient \(E/h\) vanishes at both \(s,t\). Its derivatives there are
\[
 -q'(s)D_R+bD_qR'(s),\qquad D_qR'(t)-bq'(t)D_R,
\]
both zero by the choice of \(b\) and equality of the kernels.
Multiplication by \(h\) contributes its \(n-1\) zeros, giving at
least \(n+3\) in all. The coefficient of \(q\) in \(E\) is
\((1-b)g+(bR(s)-R(t))h\ne0\). Thus \(E\equiv0\).

It follows that \(R\) is a nonconstant fractional linear function
of \(q\). Both tend to infinity at \(+\infty\), so \(R\) is affine
in \(q\). Hence \(qh\in E_\alpha\). Every coefficient of \(h\) at
\(\alpha_1,\ldots,\alpha_n\) is nonzero, so necessarily
\(\alpha_j-a=\alpha_{j-1}\) for every \(j\). Conversely this spacing
makes \(R\) affine in \(q\).

For \(a<\gamma\) equality is impossible. For fixed \(s\), as
\(t\to+\infty\) the left side of \eqref{eq:kernel} decays with
exponent \(\alpha_1-\alpha_0>a\), while the right side decays with
exponent \(a\). Continuity on \(s<t\), symmetry, and passage to
\(a=\gamma\) prove \eqref{eq:kernel} with the stated equality case.

\subsection{Coincident nodes}
Subtract \((t-s)^{-2}\) from both kernels. The finite part as
\(t\to s\) is
\[
 \frac16\mathcal S R(s),\qquad
 \mathcal S R=\frac{R'''}{R'}-\frac32\left(\frac{R''}{R'}\right)^2 ,
\]
and similarly for \(q\), by Taylor expansion. Equality of the finite
parts again forces arithmetic spacing. Indeed, in the local variable
\(z=q(x)-q(s)\), write \(R(x)-R(s)=p z+c z^2+e z^3+O(z^4)\),
\(p\ne0\). Substitution in \(\mathcal S R(s)=\mathcal S q(s)\)
gives \(e=c^2/p\). Now
\[
 E=(1-(c/p)z)(g-R(s)h)-p z h
\]
has a zero of order at least four after division by \(h\).
Its \(q\)-coefficient is nonzero, so the same variation count
forces \(E\equiv0\), with the same conclusion.

\subsection{The upper envelope and the converse}
For distinct nodes, a change of column basis ending in \(h,g\)
factors the determinant as
\[
 \Vd_\alpha(Y,s,t)=C(Y)h(s)h(t)(R(t)-R(s)),\qquad C(Y)\ne0 .
\]
For repeated nodes in \(Y\), replace repeated evaluation rows by
successive derivative rows divided by factorials, as obtained by
taking divided differences. The factorization still holds for this
determinant by the same column change. Dividing by the node
Vandermonde cancels all the factors of \(h\) coming from \(Y\);
the remaining one-variable factors are nonvanishing. The last
two-variable factor is \((R(t)-R(s))/(t-s)\), which is positive
also on the diagonal by continuity. Thus, with finite parts at
\(s=t\),
\[
 \partial_s\partial_t\log H_\alpha(Y,s,t)
   =K_R(s,t)-(t-s)^{-2}\le -B_\gamma(t-s).
\]
For the reference list the mixed derivative is \(-B_d(t-s)\).
Subtraction gives the upper bound in \eqref{eq:envelope}, strictly
at every finite configuration unless the gaps are all equal.

To see sharpness, choose any adjacent pair \(\alpha_{j-1},\alpha_j\)
with gap \(a\). Take the other nodes to be \(L c_i\) with distinct
nonzero \(c_i\), of which \(j-1\) are positive and \(n-j\) negative.
In the determinant expansion the largest coefficient of \(L\) in
the exponent is obtained by matching the rates and scale coefficients
in reverse order: exchanging any strictly like-ordered pair improves
the exponent. There are precisely two maximizing permutations,
since the coefficients for \(s,t\) are both zero. They assign the
chosen rates to \(s,t\). Up to sign and an exponential independent
of \(s,t\), the determinant therefore tends to
\[
 e^{-\alpha_{j-1}s-\alpha_jt}-e^{-\alpha_j s-\alpha_{j-1}t}.
\]
The error and its derivatives of every fixed order are exponentially
small uniformly on compact sets of \(s,t\). For \(s=t\), divide
the alternating expression and the error by \(t-s\) first;
integration of the first derivative along the segment preserves
these estimates. The divided limit is nonzero. The mixed derivative
of \(\log H_\alpha\) thus tends to \(-B_a(t-s)\). Choosing
\(a=\gamma\) proves Proposition~\ref{prop:envelope}; for \(n=1\)
the two-term determinant already gives equality.

Since \(B_a(v)\) is strictly increasing in \(a\), the supremum is
nonpositive precisely when \(d\le\gamma\). Under this condition,
even one zero of the mixed derivative requires both \(d=\gamma\)
and attainment of the supremum, giving Theorem~\ref{thm:criterion}.

\subsection{The correction at a single root}
The envelope also recovers the two sides of \eqref{eq:gap} from
\eqref{eq:cardinal}. Use \(F=T-y\), \(R_i=F/L_i\). Then
\[
 G_i(u)=\frac1{u-z_i}-\frac{R_i'(z_i)}{R_i(u)},\qquad
 G_i'(u)\le -B_\delta(u-z_i),
\]
by \eqref{eq:kernel}, with the finite part at the root. The sign
of \(R_i'\) is immaterial. We have \(G_i(+\infty)=0\), and
\(W_i=G_i(-\infty)\) exists by comparison of the fastest terms of
\(F,L_i\). An antiderivative of \(-B_\delta\) is
\[
 \Gamma_\delta(v)=\frac1v-\frac{\delta}{e^{\delta v}-1},
 \qquad
 \Gamma_\delta(-\infty)=\delta,\quad
 \Gamma_\delta(0)=\delta/2,\quad \Gamma_\delta(+\infty)=0 .
\]
Thus \(G_i(u)-\Gamma_\delta(u-z_i)\) is nonincreasing. Evaluating
at both ends and at \(z_i\) gives
\[
 \frac{\delta}{2}\le C_i\le W_i-\frac{\delta}{2}.
\]
Moreover, \(F'=\sum_i F'(z_i)L_i\) by interpolation in \(V\).
Summing the expression for \(G_i\) and letting \(u\to-\infty\)
gives \(\sum_i W_i=\lambda_n\). Substitution into \eqref{eq:loss}
now yields \eqref{eq:gap}. The two contributions of size \(\delta/2\)
come from opposite sides of the root.

\subsection{Schur polynomials and log-convexity}
For a partition \(\kappa\) padded to length \(m=n+1\), take
\(\alpha_j=j+\kappa_{m-j}\), \(0\le j<m\), and \(d=1\).
With \(r_i=e^{-x_i}\), the alternant formula gives
\(P_1(X)=s_\kappa(r)\). Since mixed derivatives in the \(x\)'s
multiply those in the \(r\)'s by \(r_i r_j\), Theorem~\ref{thm:criterion}
gives on the positive orthant
\[
 (\partial_i s_\kappa)(\partial_j s_\kappa)
     -s_\kappa\,\partial_i\partial_j s_\kappa\ge0\qquad(i\ne j),
\]
strictly unless \(\kappa=(c,\ldots,c)\).

The weak inequality also follows directly from integer
Gelfand--Tsetlin arrays and positive association. Use the increasing
top row \(\alpha\) and impose \(u_j^{(k+1)}\le u_j^{(k)}<u_{j+1}^{(k+1)}\).
With \(E_k=S_k-S_{k-1}-(k-1)\), the weight sum
\(\sum_{\rm arrays}\prod_k r_k^{E_k}\) equals \(s_\kappa(r)\).
Indeed, the column integration in \eqref{eq:integral} is replaced
by the geometric sum of \((r_i/r_m)^v\) from \(v=\alpha_{j-1}\)
to \(\alpha_j-1\); the resulting differences give the alternant
divided by \(\prod_{i<j}(r_j-r_i)\).
Permuting the two variables to the ends, the mixed derivative in
logarithmic coordinates is \(-\Cov(S_1,S_{m-1})\le0\) by the
counting-measure argument of Lemma~\ref{lem:association}.
Here the shape is fixed. In contrast, the Schur differential total
positivity of Chan, Chen, Pak and Soskin \cite[Theorem~11.6]{Schur}
uses variables marking the parts of the partition in a generating
series. The positive-orthant inequality also differs from real
stability: \(s_{(2)}(z_1,z_2)=z_1^2+z_1z_2+z_2^2\) vanishes at
\((e^{5\pi i/6},e^{\pi i/6})\).

For real rates the Gelfand--Naimark formula gives a related
convexity statement. Put \(A=\diag(e^{-d x_i})\) and let
\(D_j(U)\) denote the leading principal minor of order \(j\) of
\(U^*AU\). By the spherical function formula
\cite[\S 2.4]{Kieburg}, with parameters
\(\alpha_{m-j}/d-(m-1)/2\), the quotient \(P_d\) is a positive
constant times the unitary Haar average of
\[
 (\det A)^{\alpha_0/d}
 \prod_{j=1}^{m-1}D_j(U)^{(\alpha_{m-j}-\alpha_{m-j-1})/d-1}.
\]
When all gaps are at least \(d\), the exponents of the proper minors
are nonnegative. Cauchy--Binet expresses each minor as a positive
sum of exponentials of linear forms, and H\"older's inequality gives
log-convexity of the average. The conclusion of
Theorem~\ref{thm:criterion} specifies the sign of each off-diagonal
Hessian entry. Positive semidefiniteness alone leaves those signs
undetermined, even with zero row sums, as \(ww^\top\) for
\(w=(1,1,-2)^\top\) illustrates.

\end{document}